\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Plane quintics over a fixed ring of functions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Plane quintics over a fixed ring of functions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a finitely generated subring of a rational
function field over the rationals for which solvability
of plane quintics with integer coefficients is undecidable.
The two coordinates recover a unit whose exponents
record the integer unknowns of a Diophantine system.
Comparing second-order terms on two branches recovers
multiplication, and ramifying one branch reduces the
degree from six to five.
With the quintic fixed and the ring allowed to vary,
the construction preserves the number of integer solutions.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Let \(A\) be a subring of \(\Q(S)\) whose constants
are the ordinary integers. Can one decide which
polynomials in \(\Z[x,y]\) have a zero in \(A^2\)?
When \(A=\Z[S]\), evaluation at \(S=0\) gives an
integer point from any solution. We construct a ring
in which the distinction between a constant and a
nonconstant solution is essential. The plane curves
we use have no integer points, and the question over
the ring is undecidable even in degree five.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established the representation
of computably enumerable sets by Diophantine equations.
Denef~\cite{DenefPoly} used polynomial Pell equations
in the study of polynomial rings. Koymans and
Pagano~\cite{KP22} proved undecidability for infinite
rings finitely generated over the integers, without a
fixed bound of two on the number of unknowns. For
ordinary integers, Sun and Xie~\cite[Theorem~1.1]{SX}
give a representation with five unrestricted integers
and one with three unrestricted integers and a fourth
nonnegative integer. Our results use the classical
representation theorem alone. Both the choice of the
ring and the requirement that the coefficients belong
to \(\Z\) enter the construction.

Fix a computably enumerable complete set
\(\mathcal C\subseteq\mathbb N=\{0,1,\ldots\}\).
We write \(\mathcal O_K\) for the ring of integers
of a number field \(K\). The letter \(U\) below denotes
the parameter used in a resultant. The decision problem
asks for the two coordinates \(x,y\) only.

\begin{definition}\label{def:fifth62}
Write
\[
 H(U)=(U-1)^2(U-2),\quad K_5(U)=(U-1)^3(U-2)^2,\quad
 R(U)=1+17e(U-1).
\]
For \(X=7+17x,\ Y=14+17y\), set
\begin{equation}\label{eq:fifth62}
       \mathcal Q_e(x,y)=
       \operatorname{Res}_U\big(K_5(U)-YU,\ H(U)R(U)-XU\big).
\end{equation}
Equivalently take the determinant of multiplication by
the second polynomial modulo the first, which is monic.
This convention applies also at \(e=0\).
\end{definition}

\begin{restated}{th:fifth62}
There are effective finitely generated domains
\(\mathcal O_K\subset A'_K\subset B'_K\subset K(S)\)
defined by the same data for all number fields \(K\)
of odd degree, with fraction field \(K(S)\),
constant ring \(\mathcal O_K\) and \(B'_K\) the
normalisation of \(A'_K\), such that
\[
       e\in\mathcal C\quad\Longleftrightarrow\quad
        \exists x,y\in A'_K\quad\mathcal Q_e(x,y)=0 .
\]
Every solution in \((A'_K)^2\) lies in \((A'_\Q)^2\).
At every input there are solutions over \(B'_\Q\) and
none over \(\mathcal O_K\). Each \(\mathcal Q_e\)
is an absolutely irreducible plane quintic over \(\Q\)
with integer coefficients and affine normalisation
\(\mathbb G_m\).
\end{restated}

The change of rings is visible at a single point.
The parameter values \(U=1,2\) both give \(X=Y=0\)
in the unscaled coordinates. To explain why the
two branches carry different information, write
\(v=U-c\) at \(c=1,2\). In \(X=H(U)R(U)/U\)
the leading terms are \(-v^2\) at one and
\((1+17e)v/2\) at two. In the second substitution
\(v\) itself vanishes to order two. Thus at \(e=3\)
the constant entries in the two coefficients become
\(-1\) and \(26\), and \(-1+2\cdot26=17\cdot3\)
recovers the input. Figure~\ref{fig:quint62} shows
the change in the orders of both coordinates.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.6em,row sep=1.9em]
 {\tau_1=0} \arrow[r,"{1}"] &
 {U=1} \arrow[r,"{(2,3)}"] & {(X,Y)=(0,0)}\\
 {\tau_2=0} \arrow[r,"{2}"] &
 {U=2} \arrow[ur,swap,"{(1,2)}"] &
\end{tikzcd}
\caption{Orders in the quintic parametrisation.
The first arrows give the orders of \(U-c\) in the
two local coordinates on the base. The second arrows
give the orders of \(X,Y\) as functions of \(U-c\).
The resulting orders on the base are \((2,3)\)
and \((2,4)\).}
\label{fig:quint62}
\end{figure}

We first give a sextic for which both branches use
the same order of contact. The simpler geometry also
permits every number field up to a prescribed degree
bound, by choosing \(p\) and \(N\) sufficiently large.

\begin{definition}\label{def:sext62}
Let \(N\ge5\) be prime with \(N\notin\{11,53\}\).
Put
\[
 M=2^N-1,\quad q=17M,\quad
 V(U)=(U-1)(U-2),\quad R_e(U)=U^2+qeU+1 .
\]
Take integers \(a,b\) with \(7a\equiv45000,\ 7b\equiv27000\bmod q\).
These exist since two has order three modulo seven.
For \(X=a+qx,\ Y=b+qy\), put
\begin{equation}\label{eq:sext62}
 \mathcal P_e(x,y)=\operatorname{Res}_U
 \big(V(U)^2R_e(U)-XU,\ V(U)^3-YU\big).
\end{equation}
The two polynomials in the resultant are monic.
\end{definition}

\begin{restated}{th:sext62}
Fix in addition a prime \(p\). There are effective rings
\[
  \mathcal O_K\ \subseteq\ A_K\ \subseteq\
  B_K=\mathcal O_K[S,1/F(S)]\ \subset K(S)
\]
defined by the same integer and rational data for all
number fields \(K\) of degree \(h\) satisfying
\[
       p\nmid h,\qquad
       h\text{ odd}\quad\text{or}\quad 7^h<2^{N-1}.
\]
Here the first condition is always required.
Both rings are finitely generated domains over \(\Z\),
with fraction field \(K(S)\) and constant ring \(\mathcal O_K\).
The normalisation of \(A_K\) is \(B_K\).
For every \(e\in\mathbb N\),
\[
         e\in\mathcal C
        \quad\Longleftrightarrow\quad
         \exists x,y\in A_K\quad\mathcal P_e(x,y)=0.
\]
All such solutions already lie in \(A_\Q^2\).
In \(B_\Q\) every input has a solution. In \(\mathcal O_K\)
no input has one. The polynomial \(\mathcal P_e\) has
integer coefficients, is absolutely irreducible of total
degree six and its affine curve over \(\Q\) has
normalisation \(\mathbb G_m\).
\end{restated}

For \(N=5\) we get \(q=527\) and \(7\cdot481\equiv45000\),
\(7\cdot394\equiv27000\bmod527\). The congruence
at seventeen will exclude constant solutions in odd
degree. The second factor of \(q\) handles the remaining
degrees in the stated range.

The numbers of solutions can also be retained. Write a
finite integer system in the form~\eqref{eq:gatepoly62},
using quadratic equations for multiplication and linear
equations for addition. In each construction the auxiliary
factor \(f_0\) has value two on the two branches.
For the following assertion replace this value by eight as
specified in Section~\ref{sec:bij62}. The modified smaller
rings are denoted by \(A_K^*\) and \((A'_K)^*\).

\begin{restated}{th:bij62}
In both constructions, for each allowed \(K\), the
solutions in the modified smaller ring correspond
bijectively to the vectors \(n\in\Z^m\) in~\eqref{eq:gatepoly62}
with the designated input \(n_1=e\). The bijections
in both directions are effective. This holds for any
finite list of quadratic or lower degree relations there.

In particular fix the single plane quintic
\(\mathcal Q_0(x,y)=0\) of Definition~\ref{def:fifth62}.
For every finite system of integer polynomial equations
one can compute a finitely generated domain
\(\Z\subset A\subset\Q(S)\), with constant ring \(\Z\),
and an effective bijection between the integral solutions
of the system and the solutions of this fixed quintic
in \(A^2\). For bounded numbers of variables and equations
and bounded degrees one may keep the normalisation
\(B\) and a nonzero ideal \(I\) of \(B\) fixed, with
\(I\subset A\subset B\). Only the linear conditions on
the coefficients of order two need vary.
\end{restated}

For \(x^2+y^2=5\) the ordered absolute values are
\((1,2),(2,1)\), so the resulting ring gives eight
points on the fixed quintic. In this last problem it
is the ring that varies. Theorem~\ref{th:fifth62} fixes
the ring and varies the coefficients of the quintic.
In neither problem do we obtain a decision result for
plane quintics over \(\Z\).

\clearpage
\section[Plane sextics with integer coefficients]{Plane sextics with integer coefficients over a fixed ring}
\label{sec:sext62}

We first prove the assertion about the sextic of
Definition~\ref{def:sext62}. Its two branches have the
same contact order with a line. We will reduce one
of the orders in Section~\ref{sec:fifth62}.

\begin{theorem}\label{th:sext62}
Fix in addition a prime \(p\). There are effective rings
\[
  \mathcal O_K\ \subseteq\ A_K\ \subseteq\
  B_K=\mathcal O_K[S,1/F(S)]\ \subset K(S)
\]
defined by the same integer and rational data for all
number fields \(K\) of degree \(h\) satisfying
\begin{equation}\label{eq:degree62}
       p\nmid h,\qquad
       h\text{ odd}\quad\text{or}\quad 7^h<2^{N-1}.
\end{equation}
Here the first condition is always required.
Both rings are finitely generated domains over \(\Z\),
with fraction field \(K(S)\) and constant ring \(\mathcal O_K\).
The normalisation of \(A_K\) is \(B_K\).
For every \(e\in\mathbb N\),
\[
         e\in\mathcal C
        \quad\Longleftrightarrow\quad
         \exists x,y\in A_K\quad\mathcal P_e(x,y)=0.
\]
All such solutions already lie in \(A_\Q^2\).
In \(B_\Q\) every input has a solution. In \(\mathcal O_K\)
no input has one. The polynomial \(\mathcal P_e\) has
integer coefficients, is absolutely irreducible of total
degree six and its affine curve over \(\Q\) has
normalisation \(\mathbb G_m\).
\end{theorem}

For \(p=2\) one family thus works over all odd-degree
fields simultaneously. For any prescribed degree bound
we may instead take \(p\) above the bound and then
increase \(N\). The parameter \(p\) occurs only in the
choice of ring. In particular, even \(N=5,\ q=527\)
suffices over \(\Q\). For these data the modulus \(17\)
alone will suffice in the odd-degree argument.

\begin{example}\label{ex:sext62}
At \(N=5\) we may take \(a=481,\ b=394\), the
residues of \(45000/7,\ 27000/7\)
modulo \(527\), respectively. At \(U=7\) one has
\(V=30\) and the two coordinates before division by
\(q\) are
\[
        X=45000/7+900qe,\qquad Y=27000/7.
\]
Their reductions modulo \(17\) are \(5,3\). The two
polynomials in~\eqref{eq:sext62} reduce there to
polynomials with greatest common divisor \(U-7\).
This example illustrates recovery of the parameter.
The constant \(U=7\) itself will be excluded by
integrality at seven.
\end{example}

\subsection{Recovering a parameter on the normalisation}

Consider the two functions
\begin{equation}\label{eq:param62}
        X=\frac{V(U)^2 R_e(U)}{U},\qquad
        Y=\frac{V(U)^3}{U}.
\end{equation}
The point \(U=0\) is never a common root of the two
monic polynomials. We will use a single calculation
at \(U=7\). With \(R_0(U)=U^2+1\), put
\[
 A(U)=\frac{7V(U)^2R_0(U)-45000U}{U-7},
 \qquad
 B(U)=\frac{7V(U)^3-27000U}{U-7}.
\]
By the Sylvester determinant, or by taking the
resultant of the following two polynomials,
\begin{equation}\label{eq:det62}
\begin{aligned}
 A&=7U^5+7U^4+147U^3+903U^2+6440U-4,\\
 B&=7U^5-14U^4+133U^3+490U^2+3892U-8,\\
 \operatorname{Res}(A,B)&=-2^{12}3^8 5^{10}7^5\cdot23\cdot107 .
\end{aligned}
\end{equation}
This integer is prime to \(q\). Indeed two has order \(N\) modulo
every prime divisor of \(M\). For each odd prime in the displayed factorisation
the prime \(N\) would have to divide one of
\(2,4,6,22,106\), which is excluded.

We first check the curve assertions. Along~\eqref{eq:param62}
over \(\overline{\Q}(U)\), the two monic polynomials in
a new variable have a common root. Their greatest common
divisor has degree exactly one. In fact the Sylvester
matrix has rank at least eleven by specialising the
parameter to seven and reducing modulo seventeen,
using~\eqref{eq:det62}. Thus \(U\) is rational in \(X,Y\).
The vanishing locus of the resultant over \(\overline{\Q}\)
is exactly the image of~\eqref{eq:param62}, since the
degrees do not drop. It is irreducible. Both \(U\)
and \(U^{-1}\) are integral over the coordinate ring,
the latter by the constant coefficient \(4\) of the
first monic equation. This proves the normalisation
assertion.

The map to the projective plane is given by homogeneous
forms of degree six. On the finite chart they are
\([V^2R_e:V^3:U]\). They have no common zero there
or at infinity. A general line therefore pulls back
to a divisor of degree six and birationality gives
degree six for the image. The resultant itself has
degree at most six in \(X,Y\). For example, along
a general line \(Y=mX+c\), subtract \(m\) times
the first polynomial from the second. The new one
has degree six and is independent of \(X\). The product
formula for the resultant gives the bound. Hence the
resultant has multiplicity one. The affine substitution
in Definition~\ref{def:sext62} is invertible over \(\Q\).

We record a consequence valid over any integrally closed
characteristic-zero domain \(B_*\) in which seventeen is
a nonunit. If \(x,y\in B_*\) solve~\eqref{eq:sext62},
the same rank calculation modulo a maximal ideal over
seventeen recovers a unique \(U\) in its fraction field.
The monic equations give
\begin{equation}\label{eq:unit62}
            U\in B_*,\qquad 4/U\in B_*,
                   \qquad U\equiv7\bmod qB_* .
\end{equation}
For the last assertion reduce the equations modulo \(q\).
They give \((U-7)A(U)=(U-7)B(U)=0\) there. The
resultant identity in~\eqref{eq:det62} gives the
congruence, including all prime powers of \(q\).

\subsection{A ring defined by two second-order coefficients}

By the classical theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat}, take finitely many polynomials
\(Q_j\in\Z[n_1,\ldots,n_m]\) of degree at most two with
\begin{equation}\label{eq:gatepoly62}
 e\in\mathcal C\quad\Longleftrightarrow\quad
 \exists n\in\Z^m\quad n_1=e,\quad Q_j(n)=0\quad\text{for every }j.
\end{equation}
Use integer variables for intermediate additions and
multiplications and replace any nonnegative input to
the circuit by four squares. We keep \(n_1\) as the
designated input coordinate.

Put \(s_i=3^{i-1}\) and take \(d\) a power of \(p\)
greater than \(2s_m\). Use the following polynomials
in \(T=qS\):
\[
       g=7+T^d,\qquad J=V(g),\qquad L_n=\sum_{i=1}^m n_i T^{s_i}.
\]
Take pairwise distinct powers \(d_0,\ldots,d_m\) of \(p\),
each greater than \(7d\), and put
\begin{equation}\label{eq:factors62}
 \begin{aligned}
 f_0&=2+3J^3T^{d_0-6d},\\
 f_i&=1+3JT^{s_i}+3J^3 T^{d_i-6d}\qquad(1\le i\le m),\\
 F(S)&=g\prod_{i=0}^m f_i,\qquad B_K=\mathcal O_K[S,1/F(S)] .
 \end{aligned}
\end{equation}
All are primitive as polynomials in \(S\), since the
leading coefficients have no common prime with the
constant terms in each case. The factor \(g\) is
Eisenstein at seven in \(T\). The reciprocals of the
\(f_i\) are Eisenstein at three in \(T\). Scaling by
\(q\) preserves irreducibility over \(\Q\), and the
degrees are prime to \(h\). Consequently each stays
irreducible over \(K\), by the tower law applied to
a root. By primitivity \(B_K\cap K=\mathcal O_K\).
Indeed at each finite place the minimum coefficient
valuation of \(F\) is zero, and minimum coefficient
valuations add under multiplication.

Define the two spaces
\[
     E_c=\Q[T]/(g-c),\quad c=1,2 .
\]
Every element has a unique representative of degree
less than \(d\). The powers
\(1,T^{s_i},T^{s_i+s_j}\ (i\le j)\) are distinct
by base three. Therefore a linear functional on the
coefficients of
\[
                        (1+\rho L_n)^2
\]
can recover any polynomial in \(n\) of degree at most
two, for either of the nonzero constants
\(\rho=-3,6\). Indeed the constant coefficient is one,
the single digits have coefficients \(2\rho n_i\),
the doubled digits have coefficients \(\rho^2 n_i^2\),
and the distinct pairs have coefficients
\(2\rho^2 n_i n_j\).

For a quadratic or lower degree polynomial \(Q\) denote
the functional just constructed by \(\lambda_{c,Q}\)
on \(E_c\), using \(\rho=-3\) at \(c=1\) and
\(\rho=6\) at \(c=2\). For \(w=(w_1,w_2)\in E_1\oplus E_2\) put
\[
 D_Q(w)=2\big(\lambda_{2,Q}(w_2)-\lambda_{1,Q}(w_1)\big).
\]
Let \(\mathcal V\) be the rational linear subspace defined by
\begin{equation}\label{eq:space62}
 D_{Q_j}(w)=0\quad\text{for all }j,\qquad
 qD_{n_1}(w)=\lambda_{1,1}(w_1)-2D_1(w).
\end{equation}
The notation \(D_1\) uses the constant polynomial one.
At the two special vectors
\begin{equation}\label{eq:sample62}
 w_1=(2+qe)(1-3L_n)^2,\qquad
 w_2=(5/2+qe)(1+6L_n)^2
\end{equation}
one has \(D_Q(w)=Q(n)\) and
\(\lambda_{1,1}(w_1)-2D_1(w)=qe\). In particular the
linear equations of the subspace are independent of \(e\).

Define \(A_K\) by the following conditions on \(z\in B_K\).
There must be one \(\gamma\in K\) and a vector
\(w\in\mathcal V\otimes_\Q K\) with
\begin{equation}\label{eq:ring62}
 z\equiv\gamma+(g-c)^2 w_c\pmod{(g-c)^3}
                                      \qquad(c=1,2).
\end{equation}
These congruences are taken over \(K\) in the variable
\(T\). They are defined since \(F\) is a unit modulo
each \(g-c\) there. They say that the values coincide,
the first-order terms vanish and the two second-order
terms satisfy~\eqref{eq:space62}. The product of two
terms of order two vanishes modulo the cube. Hence
\(A_K\) is a subring containing \(J^3 B_K\).

Here some care is needed since \(J\) need not be
monic in \(S\). One has
\[
  B_K/J^3B_K\simeq
          \mathcal O_K[1/(2q)][T]/(J^3).
\]
Indeed \(f_0\equiv2\bmod J^3\) and \(f_0\) is inverted.
Also \(J^3\) has constant term \(30^3\), prime to \(q\),
and its other terms are divisible by \(q\) in the
\(S\) coordinate. This makes \(q\) invertible in the
quotient. Conversely, after inverting \(2q\) and
using \(T=qS\), the displayed factors are all units
modulo \(J^3\). For \(g\) this follows from the
values one and two on the respective factors.
Every element lifting a constant in the displayed
quotient belongs to \(A_K\) by~\eqref{eq:ring62}.
Thus the quotient is finite as a module over the
image of \(A_K\), by monicity in \(T\).
Lifting generators and including one shows that
\(B_K\) is finite over \(A_K\). The Artin--Tate lemma
gives finite generation of \(A_K\) over \(\Z\).
For effectiveness take the module generators
\(1,T,\ldots,T^{6d-1}\). Express their products and
the algebra generators of \(B_K\) as module combinations
by reducing in the quotient and putting each remaining
multiple of \(J^3\) into the coefficient of one.
Include all resulting coefficients in a generating list
for \(A_K\). The span of the module generators over
the algebra so obtained already equals \(B_K\),
by closure under multiplication. Adjoin \(J^3\)
times the module generators to the list. This includes
the entire common ideal in the generated algebra.
Finally lift the constant generators of the indicated
quotient and the allowed order-two vectors. The latter
are obtained by clearing the rational matrix
in~\eqref{eq:space62} and using Smith reduction.
Its integral kernel basis stays a basis under the flat
extension to \(\mathcal O_K[1/(2q)]\). The two factors
\(g-1,g-2\) differ by one, so the lifts exist and are
computable by the Chinese remainder theorem. The residues
of these generators give exactly the permitted subring,
which proves effectiveness.
The common nonzero ideal gives equality
of fraction fields. Finally \(B_K\) is normal.

\subsection{Pinning an exponent and reading the input}

\begin{proof}[Proof of Theorem~\ref{th:sext62}]
Suppose first that \(x,y\) solve the equation in \(B_K\).
By~\eqref{eq:unit62} and unique factorisation in \(K[S]\)
there is an expression
\[
       U=Cg^k f_0^l\prod_{i=1}^m f_i^{n_i},
       \qquad k,l,n_i\in\Z,\qquad
                   C,\ 4/C\in\mathcal O_K.
\]
Indeed every order outside the displayed factors vanishes
and the constant and its reciprocal times four are
in \(B_K\cap K\) after removing these units.
Modulo \(q\) the factors are \(7,2,1,\ldots,1\).
The reduction of \(B_K\) is
\((\mathcal O_K/q\mathcal O_K)[S]\), since \(14\)
is invertible there. Hence
\begin{equation}\label{eq:clock62}
                  C\,7^k 2^l\equiv7\bmod q\mathcal O_K.
\end{equation}

We claim \(k\ne0\). Otherwise take norms, using that
the norm is the determinant on the integral lattice.
The norm of \(C\) is a signed power of two since it
divides \(4^h\). Negative exponents of two in the
congruence can first be cleared. We obtain
\[
                   7^h\equiv\pm 2^j\bmod q
                   \qquad\text{for some }j\in\Z .
\]
If \(h\) is odd, reduce modulo seventeen. Both signs
and two are squares, whereas \(7^8\equiv-1\bmod17\).
In the other case reduce modulo \(M=2^N-1\) and take
\(0\le j<N\). A positive sign would give equality
of \(7^h\) and \(2^j\). With a negative sign the least
possible positive residue is \(2^{N-1}-1\), so the
only possible equality under~\eqref{eq:degree62} is
\(7^h=2^{N-1}-1\). This is impossible modulo three
since \(N\) is odd. This proves the claim.

Now require \(x,y\in A_K\). At \(g=1,2\) the
respective values of \(U\) are
\[
                   u_1=C2^l,\qquad u_2=C2^{l+k}.
\]
These are nonzero and distinct. By~\eqref{eq:ring62}
the two values of \(Y\) agree and both first-order
terms vanish. Modulo \((g-c)^2\) one has
\[
 U\equiv u_c\left(1+(g-c)
       \left(\frac{k}{c}+3(2c-3)L_n\right)\right).
\]
The coefficient in parentheses is nonzero in \(E_c\otimes K\)
because its constant term is \(k/c\) and its degree
is less than \(d\). A nonzero scalar in \(K\) cannot
annihilate it. As
\[
 \frac{d}{dU}\frac{V(U)^3}{U}
           =\frac{V(U)^2}{U^2}(5U^2-6U-2),
\]
a nonzero common value of \(Y\) would force \(u_1,u_2\)
to be the two distinct roots of \(5U^2-6U-2\).
Their ratio would be negative since the roots are real
of opposite signs. But \(u_2/u_1=2^k>0\).
Thus \(Y\) vanishes at both values, giving
\(\{u_1,u_2\}=\{1,2\}\).
If \(u_1=2\), then \(k=-1\) and~\eqref{eq:clock62}
would imply \(2\equiv49\bmod17\). Consequently
\[
                      k=1,\qquad C2^l=1 .
\]
This uses the first-order terms at the singular point
of the base to avoid any assumption that the plane
parametrisation is everywhere injective.

The coefficients of \(U-u_c\) to first order in \(g-c\)
are now \(1-3L_n\) and \(1+6L_n\), respectively.
At both values \(V'(u_c)^2=1\).
The second-order term of \(X\) in~\eqref{eq:param62}
is therefore precisely~\eqref{eq:sample62} on the two
branches, and \(Y\) vanishes to order at least three.
The affine change of coordinates multiplies the
second-order vectors by a common nonzero rational
scalar. Thus~\eqref{eq:ring62} for both coordinates
is equivalent to~\eqref{eq:space62} on the displayed
vectors, which gives exactly~\eqref{eq:gatepoly62}.
This proves necessity.

Also \(C=2^{-l}\) is rational. Hence \(U,X,Y,x,y\)
are rational functions over \(\Q\). We have
\(B_K\cap\Q(S)=B_\Q\), by multiplying by a sufficiently
large power of \(F\) and using
\(\mathcal O_K\cap\Q=\Z\). The conditions in
\eqref{eq:ring62} descend by rational linear algebra,
so \(x,y\in A_\Q\).

Conversely, given \(n\) in~\eqref{eq:gatepoly62},
put \(U=g\prod_i f_i^{n_i}\), with the product
over \(1\le i\le m\). This is a unit in \(B_\Q\)
congruent to seven modulo \(q\). By~\eqref{eq:param62}
the two functions \(X,Y\) belong to \(B_\Q\)
and are congruent to \(a,b\) modulo \(q\).
Consequently \(x,y\in B_\Q\), and the preceding
second-order computation gives \(x,y\in A_\Q\).
Without the second-order restriction one can take
\(U=g\) at every input. A constant solution, on the
other hand, would have constant \(U\) by the
degree-one greatest common divisor over \(K\),
contrary to \(k\ne0\).
\end{proof}

\begin{example}\label{ex:quadratic62}
Consider the single relation \(n_2=n_1^2\).
Take \(e=3\), \(n_1=3\), \(n_2=9\) and \(d>6\).
Then \(L_n=3T+9T^3\). For \(\rho=-3,6\) the
coefficients of \(T^3,T^2\) in \((1+\rho L_n)^2\)
are \(18\rho,9\rho^2\). Dividing by \(2\rho,\rho^2\)
and subtracting gives \(9-9=0\). Replacing \(9\)
by \(8\) in \(n_2\) gives \(8-9=-1\), and taking
twice the difference of the two scaled tests in
\eqref{eq:sample62} retains that value. The input
condition gives \(3q=(2+3q)-2\) in both cases.
\end{example}

\section[Plane quintics]{A quintic from a ramified branch}
\label{sec:fifth62}

The sextic construction uses two parameters where both
coordinate functions have zero derivative. The same
order of vanishing on the base can instead be obtained
by ramifying the parameter at one of the two values.
We keep \(\mathcal C\) and the system~\eqref{eq:gatepoly62}.

\begin{theorem}\label{th:fifth62}
There are effective finitely generated domains
\(\mathcal O_K\subset A'_K\subset B'_K\subset K(S)\)
defined by the same data for all number fields \(K\)
of odd degree, with fraction field \(K(S)\),
constant ring \(\mathcal O_K\) and \(B'_K\) the
normalisation of \(A'_K\), such that
\[
       e\in\mathcal C\quad\Longleftrightarrow\quad
        \exists x,y\in A'_K\quad\mathcal Q_e(x,y)=0 .
\]
Every solution in \((A'_K)^2\) lies in \((A'_\Q)^2\).
At every input there are solutions over \(B'_\Q\) and
none over \(\mathcal O_K\). Each \(\mathcal Q_e\)
is an absolutely irreducible plane quintic over \(\Q\)
with integer coefficients and affine normalisation
\(\mathbb G_m\).
\end{theorem}

\begin{example}
At \(U=3\) the two unscaled functions are
\(X=4(1+34e)/3,\ Y=8/3\), giving \(X\equiv7,\ Y\equiv14\)
modulo seventeen. The two second-order coefficients
at the branches used below have constant terms
\(-1,(1+17e)/2\). Thus at \(e=3\) they are \(-1,26\).
Adding the first to twice the second gives \(51=17\cdot3\).
\end{example}

\begin{proof}
In the parametrisation \(X=HR/U,\ Y=K_5/U\), the
common parameter is nonzero since \(K_5(0)=-4\).
At the specialisation in the example the cofactors
\[
     (3H-4U)/(U-3)=3U^2-3U+2,\qquad
     (3K_5-8U)/(U-3)=3U^4-12U^3+21U^2-12U+4
\]
have resultant \(576\), a unit modulo seventeen.
As in~\eqref{eq:det62}, the common root is unique
over the generic point and also at every solution in
a normal domain in which seventeen is a nonunit.
For the rank argument one can take the matrix of
multiplication in Definition~\ref{def:fifth62}. Its
nullity over a field equals the degree of the common
divisor, even when the second polynomial drops degree.
Reduction at seventeen gives rank four. In the normal
domain we have
\[
                 U,\ 4/U\ \text{integral in the ring},
                   \qquad U\equiv3\bmod17 .
\]
Indeed the first two claims follow from the monic
polynomial for \(U\) and its constant term.
The last follows from the two cofactors.
The three projective coordinates \(HR,K_5,U\)
homogenised to degree five have no common zero.
The same birational degree argument as for the sextic
applies. On a general line \(Y=mX+c\), subtract \(m\)
times \(HR-XU\) from \(K_5-YU\), leaving the monic
quintic \(K_5-cU-mHR\) independent of \(X\).
This preserves the resultant by the product formula
at the roots of the second polynomial. Taking the
product at the five roots of the new first polynomial
bounds its degree by five, including at \(e=0\).
This also proves the
assertion about the affine normalisation.

Put \(T=17S\), take \(d>2s_m\) a power of two,
and set
\[
 z=1+T^d,\qquad g=2+z^2,\qquad
 J=(g-1)z,\qquad V(g)=(g-1)(g-2).
\]
For pairwise distinct powers of two \(d_i>10d\) use
\[
 \begin{aligned}
 f_0&=2+3J^3T^{d_0-9d},\\
 f_i&=1+3V(g)T^{s_i}+3J^3 T^{d_i-9d}
                    \qquad(1\le i\le m),\\
 B'_K&=\mathcal O_K[S,1/(g f_0\cdots f_m)] .
 \end{aligned}
\]
The \(f_i\) are again irreducible by reciprocal
Eisenstein at three. For \(g\), a root gives
\(T^d=-1\pm\sqrt{-2}\). In \(\Z[\sqrt{-2}]\)
the element on the right has norm three, so its
principal ideal is prime. The corresponding binomial
is Eisenstein at this ideal and the field of a root
contains \(\sqrt{-2}\). Thus
\(g\) is irreducible over \(\Q\) of degree \(2d\).
All the factors stay irreducible over \(K\) by oddness
of the degree. They are primitive in \(S\).

For the two congruences defining \(A'_K\) use
\(\tau_1=g-1,\ \tau_2=z\). They are coprime with
product \(J\). Require
\[
        w\equiv\gamma+\tau_c^2 v_c\bmod\tau_c^3
             \qquad(c=1,2)
\]
for the same constant \(\gamma\) and representatives
\(v_c\) of degrees less than \(\deg\tau_c\).
Let \(\lambda_Q\) be the coefficient functional for
\((1-3L_n)^2\) used above, now on the first space.
Write \([1]v\) for the constant coefficient of the
specified representative. Impose
\begin{equation}\label{eq:fivegate62}
       \lambda_{Q_j}(v_1)=0\quad\text{for all }j,\qquad
       -17\lambda_{n_1}(v_1)=2[1]v_2+[1]v_1 .
\end{equation}
Again these are linear conditions on the two terms of
order two. The quotient by \(J^3\) is
\(\mathcal O_K[1/34][T]/(J^3)\), since \(J(0)=2\)
and \(f_0\equiv2\bmod J^3\). The argument for
\eqref{eq:ring62} gives the asserted ring properties.

At any solution in \(B'_K\) write
\(U=Cg^k f_0^l\prod_{i=1}^m f_i^{n_i}\), with
\(C,4/C\in\mathcal O_K\) as before. Here
\(C3^k2^l\equiv3\bmod17\), which excludes \(k=0\)
by oddness of the degree, since three is a nonsquare.
The values at the two branches are
\(u_1=C2^l,\ u_2=C2^{l+k}\).
At \(\tau_1=0\) the first-order term of \(U\)
is \(u_1(k-3L_n)\ne0\). If \(x,y\in A'_K\), the
first-order term of \(Y\) must vanish. Now
\[
 U K_5'(U)-K_5(U)
        =(U-1)^2(U-2)(4U^2-5U-2).
\]
The quadratic factor has discriminant \(57\) and hence
has no root in \(K\). It follows that \(u_1=1\) or
\(2\). Equality of the two values of \(Y\) forces
\(u_2\) to be the other one. The reversed assignment
would give \(2\equiv9\bmod17\), so \(k=1,\ C2^l=1\).

On the first branch \(U=1+(1-3L_n)\tau_1\bmod\tau_1^2\).
On the second branch \(g=2+\tau_2^2\), giving
\(U=2+(1+6L_n)\tau_2^2\bmod\tau_2^3\).
Thus \(Y\) vanishes to order at least three on each
branch, and \(X\) has the following two second-order
coefficients:
\[
       v_1=-(1-3L_n)^2,\qquad
       v_2=\tfrac12(1+17e)(1+6L_n).
\]
Neither representative needs further reduction.
Equation~\eqref{eq:fivegate62} therefore imposes
exactly \(Q_j(n)=0\) and \(17n_1=17e\).
Conversely use \(U=g\prod_{i=1}^m f_i^{n_i}\).
It is a unit reducing to three, so division by seventeen
in the two affine coordinates is valid. These expansions
give the required congruences. Descent follows from
\(C=2^{-l}\) as before. Taking \(U=g\) gives points
in the normalisation at every input, whereas a constant
solution would require \(k=0\).
\end{proof}

\begin{proposition}\label{prop:tangent62}
Let an integral plane curve in characteristic zero have
two distinct points on its normalisation mapping to the
same affine point. Suppose a line through that image
has contact orders at least \(r,s\) on the two branches
and does not contain the curve. Then the degree is at
least \(r+s\). In particular the degrees six and five
are minimal for the respective contact conditions of
Theorems~\ref{th:sext62} and~\ref{th:fifth62}.
\end{proposition}
\begin{proof}
The pullback of the line to the normalisation of the
projective closure has degree equal to the degree of the
curve. The two points account for at least \(r+s\).
For \(Y=0\) in the unscaled coordinates the orders are
\(3,3\) and \(3,2\), respectively.
\end{proof}

The lower bound concerns the stated contact orders only.
The order two on the second branch of the quintic
becomes order four on the base because \(g-2=z^2\).
This is where ramification saves one degree.

\begin{corollary}\label{cor:arity62}
There is a fixed effectively presented, finitely generated
domain \(A\) with \(A\cap\Q=\Z\) and fraction field \(\Q(S)\)
for which the least number of unknowns allowing undecidability
with integer coefficients is two. In two, three and four
unknowns it suffices to use absolutely irreducible quintics.
The same families work over all the rings \(A'_K\) in
Theorem~\ref{th:fifth62}.
\end{corollary}
\begin{proof}
Take \(A=A'_\Q\). Any root in \(K(S)\) of a nonzero
univariate integer polynomial lies in \(K\), since
a nonconstant rational function is transcendental over
\(K\). Thus it suffices to factor over \(K\) and test
integrality of the linear roots. For three unknowns put
\(x=x_1+x_3,\ y=x_2\). For four put
\(x=x_1+x_3,\ y=x_2+x_4\). These substitutions
are projections after invertible linear changes.
They preserve degree and absolute irreducibility and
cover all pairs over the same ring. These two higher
arities are direct consequences of the plane result.
\end{proof}

Both constructions have a further uniformity property.
Choose \(\mathcal C\) to be the image of a universal
computably enumerable set of pairs of nonnegative integers
under the injective polynomial
\((i+n)(i+n+1)+2n\). Fixing the index \(i\) of any
computably enumerable set gives an integer polynomial
family for membership of \(n\), over the same ring.
The constant input \(e\) does not count among the unknowns.

The exact computations in \path{checks/check_sext62.py}
and \path{checks/check_fifth62.py} concern finite examples.
The two proofs are independent of the mixed representation.
The absence of solutions in the constant rings is also the
reason neither theorem gives undecidability over the
ordinary integers.

\section[Preserving the number of solutions]{One fixed quintic and the number of integer solutions}
\label{sec:bij62}

For a decision problem the exponent of \(f_0\) in the
preceding constructions was harmless. For counting,
we must recover it uniquely. We make a change in the
definition of the ring only. Throughout this section
replace the factor \(f_0\) of the sextic and quintic by
\[
            f_0^*=8+3J^3 T^{d_0-3\deg_T J}.
\]
All other data are unchanged. We use a superscript
\(*\) on the two rings formed with this factor.

\begin{theorem}\label{th:bij62}
In both constructions, for each allowed \(K\), the
solutions in the modified smaller ring correspond
bijectively to the vectors \(n\in\Z^m\) in~\eqref{eq:gatepoly62}
with the designated input \(n_1=e\). The bijections
in both directions are effective. This holds for any
finite list of quadratic or lower degree relations there.

In particular fix the single plane quintic
\(\mathcal Q_0(x,y)=0\) of Definition~\ref{def:fifth62}.
For every finite system of integer polynomial equations
one can compute a finitely generated domain
\(\Z\subset A\subset\Q(S)\), with constant ring \(\Z\),
and an effective bijection between the integral solutions
of the system and the solutions of this fixed quintic
in \(A^2\). For bounded numbers of variables and equations
and bounded degrees one may keep the normalisation
\(B\) and a nonzero ideal \(I\) of \(B\) fixed, with
\(I\subset A\subset B\). Only the linear conditions on
the coefficients of order two need vary.
\end{theorem}

\begin{example}
Given \(x^2+y^2=5\), take \(n_1=0,\ n_2=x,\ n_3=y\)
and the relation \(n_2^2+n_3^2=5\). The parameter is
\(U=g f_2^x f_3^y\). The two ordered pairs of absolute
values \((1,2),(2,1)\) have four sign choices each,
so the fixed quintic has exactly eight points in the
resulting ring. Replacing five by three gives zero points,
since a sum of two squares cannot be three modulo four.
Both rings have the same normalisation and the same
ideal \(J^3B\).
\end{example}

\begin{proof}
Primitivity and reciprocal Eisenstein at three still
hold, and inverting the image of eight in the quotient
by \(J^3\) is equivalent to inverting two.
The congruence in the norm argument now contains
\(8^l\) in place of \(2^l\), so the exclusion of
\(k=0\) is unchanged. The two values at the branches
are now \(C8^l\) and \(C8^l2^k\). All the first- and
second-order calculations for the normalised unit are
unchanged. Hence \(k=1,\ C8^l=1\).
Previously \(C2^l=1\) and \(C,4/C\in\mathcal O_K\)
allowed the three candidates \(C=1,2,4\).
Now \(C=8^{-l}\) is rational. Both \(C\) and \(4/C\)
must be integers, so \(l=0,\ C=1\).

It follows that every point comes from precisely one
parameter
\[
                        U=g\prod_{i=1}^m f_i^{n_i}.
\]
From a point, the linear greatest common divisor in
\(K(S)[U]\) recovers the parameter. Orders at the
distinct irreducibles \(f_i\) then recover the entire
vector, and the forward formulas determine the point
from that vector. This proves both uniqueness and
effectivity.

For an arbitrary system introduce one variable for
each input variable and one for each intermediate
value in a fixed arithmetic circuit. Use addition,
multiplication and integer constants, with zero
required at every output. These extra variables have
unique values at each input tuple. Reserve a separate
coordinate \(n_1=0\) and apply the first assertion
to the resulting list over \(K=\Q\). No sum of four
squares is used in this step. For fixed bounds on the
numbers and degrees, take all monomials up to the
degree bound, with zero coefficients allowed, and
use one fixed multiplication scheme. The equations
at the outputs are linear combinations of these
monomials. This fixes \(m,d,d_i\), the polynomials
in \(T\), the normalisation and the ideal \(J^3 B\).
All dependence on the integer coefficients is now
in the linear conditions~\eqref{eq:fivegate62}.
\end{proof}

One may also keep the ring fixed and vary the quintic
within the family of Definition~\ref{def:fifth62}. In
this direction the count refers to the integer vectors
for the chosen representation of the input set,
which need not be unique. In particular the bijection
does not assert the existence of a finite-fold
representation for every computably enumerable set.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}